\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,top=29mm,bottom=29mm,left=30mm,right=30mm,headheight=15pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amsthm,amssymb}
\usepackage{fancyhdr,xcolor,microtype}
\definecolor{links}{RGB}{32,66,91}
\usepackage[bookmarksopen,pdfencoding=auto,colorlinks,linkcolor=links,urlcolor=links,citecolor=links]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{mainthm}{Theorem}
\theoremstyle{definition}

\theoremstyle{remark}

\providecommand{\restriction}{\upharpoonright}

\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\Forc}{\mathbb P}

\newcommand{\Cclass}[1]{C^{(#1)}}

\newcommand{\reference}[1]{\par\smallskip\noindent\hangindent=1.35em\hangafter=1 #1\par}
\hypersetup{pdftitle={Global GCH and the C(n) hierarchies of globally superstrong and ultrastrong cardinals},pdfauthor={Suhan Li},pdfsubject={Large cardinals and class forcing}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\linespread{1.08}\selectfont Global GCH and the \(C^{(n)}\) hierarchies of globally superstrong and ultrastrong cardinals\par}
\vspace{12pt}
{\large Suhan Li\par}
\vspace{4pt}
{\small Preprint\enspace\textperiodcentered\enspace 30 December 2026\par}
\end{center}
\vspace{2pt}
\begin{abstract}
We address both branches of Cai and Tsaprounis' Question 3.17. The canonical forcing for global GCH preserves the required finite levels of rank correctness at the targets of the embeddings. A reflection argument takes place in a fixed set forcing, including when the target rank is singular. For the ultrastrong branch a finite sequence of quotient lifts reaches a sufficiently large cutoff without requiring \(j(\kappa)>\lambda\) at the requested length \(\lambda\).
\end{abstract}
\medskip

\section{Two preservation questions}
Write \(\Cclass{m}=\{\theta:V_\theta\prec_{\Sigma_m}V\}\), with
\(\Cclass{0}=\Ord\). We work in ZFC. An embedding in the large-cardinal
definitions has domain \(V\), transitive target \(M\), and critical point
\(\kappa\). Fix a positive integer \(n\). In each of the following definitions
one asks, for every ordinal \(\lambda\geq\kappa\), for such an embedding
\(j\) with \(t=j(\kappa)\in\Cclass{n}\). The other requirements are
\[
\begin{array}{ll}
\Cclass{n}\text{-global superstrongness} & t>\lambda,\quad V_t\subseteq M,\\[2pt]
\Cclass{n}\text{-ultrastrongness} & V_{j(\lambda)}\subseteq M .
\end{array}
\]
In the second line the image of the critical point need not exceed the
requested length. These are Definitions 3.4 and 2.4 of Cai and Tsaprounis
[1]. This distinction determines the lifting argument.

Let \(\Forc\) be the canonical reverse Easton iteration of [2, Theorem 2],
used in [1, Proposition 3.15]. At stage \(\alpha\) it collapses the current
\(2^{\aleph_\alpha}\) to \(\aleph_{\alpha+1}\) by conditions of size at most
\(\aleph_\alpha\). Limits are direct at regular stages and inverse at
singular stages. We use the canonical collapse presentations, with bounded
sets of names for conditions. Write \(\Forc_\xi\) for the iteration of
length \(\xi\) and \(G_\xi\) for the initial part of a generic \(G\).
We use Friedman's results that this forcing gives global GCH and preserves
strongly inaccessible cardinals. Throughout, “inaccessible” means
strongly inaccessible.

\begin{mainthm}
For each finite \(n>1\), forcing with \(\Forc\) preserves both
\(\Cclass{n}\)-globally superstrong cardinals and
\(\Cclass{n}\)-ultrastrong cardinals.
\end{mainthm}

This addresses Question 3.17 of [1]. The ordinary lifting result in [2]
already deals with the target of a superstrong embedding, even if the
target is singular in \(V\). The extra task is to preserve its correctness
in the new universe. A second problem arises for ultrastrong embeddings,
where the rank to be included can be substantially higher. We handle the
first problem by reflection of a set-forcing test and the second by
successive lifts between two fixed hereditary-size structures. We use
neither an equivalence at the higher levels with \(\Cclass{n}\)-extendibility
nor a strengthening of the second definition above. For preservation
results for extendibility see [4].

\section{Bounded names and the reflection test}

\paragraph{Set intervals.}
Each \(\Forc_\alpha\) embeds completely into \(\Forc_\beta\) for
\(\alpha\leq\beta\). In the initial extension every such set tail is
weakly homogeneous. Indeed the collapse at each coordinate has an
ordinal-defined name, invariant under automorphisms already constructed.
Given two conditions, extend the automorphism at a successor by a name
for a collapse automorphism making the two coordinates compatible below
the current common strengthening. Use the identity outside the
required supports. At limits the coherent automorphisms combine, and
the strengthening has support in the union of the two given supports.
This union is bounded wherever direct limits require it. The same
argument applies to the entire set iteration.

Consequently, if \(p\) forces an assertion over \(\Forc_\beta\) about
the full rank of height \(\beta\) with parameters named over
\(\Forc_\alpha\), then \(p\restriction\alpha\) already forces it over
\(\Forc_\beta\). In an initial extension containing the restriction,
the quotient automorphisms fix the parameters and the definition of
the full rank. The truth value of this assertion in the quotient is
therefore decided by its top condition. Only the interpretation of
the name for the rank has to be invariant.

\paragraph{Size and rank.}
For inaccessible \(\eta\), every \(\Forc_\xi\), \(\xi<\eta\), has a
presentation in \(V_\eta\) of size \(<\eta\). Inductively, a forcing of
size \(<\eta\) preserves the regular strong limit \(\eta\). Hence the
stage cardinals and collapse data below \(\eta\) are bounded there.
Canonical names for the conditions can be taken in \(V_\eta\), and
products of fewer than \(\eta\) sets of size \(<\eta\) have size
\(<\eta\). The direct limit gives \(\Forc_\eta\subseteq V_\eta\) and
\(|\Forc_\eta|\leq\eta\).

For a ground inaccessible \(\delta\) we have
\begin{equation}\label{eq:bounded}
 (V[G])_\delta=V_\delta[G_\delta]
 =\{\tau^{G_\delta}:\tau\in V_\delta
                    \text{ is a }\Forc_\delta\text{-name}\}.
\end{equation}
In fact, an object of the left side has hereditary size \(<\delta\) in
the extension. Code it by a pointed well-founded extensional relation on
an ordinal of size \(<\delta\). Choose a sufficiently large ground bound
below \(\delta\) on this code. Progressive closure of the iteration
[2, proof of Theorem 2] puts the code in an initial extension of length
\(\xi<\delta\). The collapse recovers the object there. Small set forcing
in \(V_\delta\) gives a name in \(V_\delta\), which translates to the
required name. The converse follows by induction on the name. The
argument also works in any set extension by a longer initial segment.

Let \(L\) be the class of ground limit points of the inaccessibles.
For \(\beta\in L\) take the union of \eqref{eq:bounded} to obtain
\begin{equation}\label{eq:union}
 (V[G])_\beta=(V[G_\beta])_\beta
 =\bigcup_{\substack{\delta<\beta\\\delta\ {\rm inaccessible\ in}\ V}}
     V_\delta[G_\delta].
\end{equation}
There is a canonical set \(\Forc_\beta\)-name \(\dot W_\beta\) for the
right side. Take all the names in \eqref{eq:bounded} at the indicated
cuts, translate them along the initial embeddings, and list them with
the top condition. Even for singular \(\beta\) the list is a set. We
impose no rank bound of \(\beta\) on the translated names or on the
conditions in \(\Forc_\beta\).

For \(\tau\) an initial name and \(\varphi\) fixed, the test
\begin{equation}\label{eq:test}
 p\Vdash_{\Forc_\beta}\varphi^{\dot W_\beta}(\tau)
\end{equation}
is absolute to a ground inaccessible \(V_\eta\) with \(\eta>\beta\)
containing the parameters. The iteration, the initial embeddings and
the union-name are computed there by the preceding size argument.
Relativization to the set name bounds the quantifiers, so the ordinary
set-forcing recursion for bounded formulas is absolute. This accounts
for all forcing relations used in the following reflection.

\begin{theorem}\label{th:rank}
Suppose there is a proper class of inaccessibles. For every finite
\(m\geq 1\), each ground \(\theta\in\Cclass{m}\cap L\) remains
\(\Sigma_m\)-correct in \(V[G]\). For \(m\geq 2\) the condition
\(\theta\in L\) follows from the other hypotheses.
\end{theorem}
\begin{proof}
Recall that \(\Cclass{k}\) is a definable closed unbounded class, with
a \(\Pi_k\) definition for \(k\geq1\). Inaccessibility is expressible
by a \(\Pi_1\) condition, and so is membership in \(L\) by closure under
bounded quantifiers. For \(m\geq2\), \(L\cap\Cclass{m-1}\) is unbounded.
The assertion that it contains a member above a specified ordinal is
\(\Sigma_m\). Reflecting it into \(V_\theta\) and using correctness for
the predicate on a returned ordinal gives unboundedly many actual such
members below \(\theta\). In particular \(\theta\in L\).

We argue by induction. For \(m=1\), the preserved inaccessibles show that
\(H_\theta=V_\theta\) in the extension. This gives \(\Sigma_1\)-correctness.
Now fix \(m\geq2\) and assume
\[
 V[G]\models\varphi(a)\equiv\exists x\,\psi(x,a),\qquad
 \psi\in\Pi_{m-1},\quad a\in(V[G])_\theta.
\]
Take a witness \(b\). By \eqref{eq:union} choose an inaccessible
\(\alpha<\theta\) and a \(\Forc_\alpha\)-name \(\tau\in V_\alpha\)
for \(a\). Choose \(\beta_0>\alpha\) in \(L\cap\Cclass{m-1}\) so high
that its extension rank contains \(b\). By induction that rank satisfies
\(\psi(b,a)\). By the set-forcing truth lemma some \(p_*\in G_{\beta_0}\)
forces \eqref{eq:test} at \(\beta_0\). The projection
\(q=p_*\restriction\alpha\in G_\alpha\) forces the same statement.

For any \(r\leq q\) in \(\Forc_\alpha\), use the following assertion in
the ground universe.
\begin{quote}
There are \(\beta>\alpha\) in \(L\cap\Cclass{m-1}\), an inaccessible
\(\eta>\beta\), \(R=V_\eta\), and a condition \(p\) such that \(R\)
verifies that \(p\in\Forc_\beta\) extends \(r\) and satisfies
\eqref{eq:test} with its canonical union-name.
\end{quote}
Use \(\beta_0\), sufficiently large \(\eta\), and \(p=r\) to see this.
The complexity is \(\Sigma_m\). Indeed the correctness test is
\(\Pi_{m-1}\), membership in \(L\) and inaccessibility are \(\Pi_1\),
and \(R=V_\eta\) has a \(\Sigma_2\) definition (include the hierarchy
up to \(\eta\) in the existential block). Satisfaction of the fixed
formula in the given set is bounded after relativization. In particular
the entire calculation of \eqref{eq:test} is internal to \(R\).

The parameters belong to \(V_\theta\), including \(r\) since the cut
\(\alpha\) is inaccessible. Reflect the assertion there. Its witnesses
with the auxiliary existential data are genuine by lower-level
correctness and the stated absoluteness, and \(\beta,\eta<\theta\).
Project \(p\) to obtain \(p\restriction\alpha\leq r\) forcing
\eqref{eq:test} at this \(\beta\). Thus these projections form a ground
set dense below \(q\) in the single forcing \(\Forc_\alpha\). Meeting it
with \(G_\alpha\) gives an actual \(\beta<\theta\) with
\((V[G])_\beta\models\varphi(a)\). A witness there satisfies
\(\psi\) first in \(V[G]\) and then in \((V[G])_\theta\) by induction
at \(\beta\) and at \(\theta\). Conversely a witness in the latter rank
lifts by the induction hypothesis at \(\theta\). This proves the induction.
\end{proof}

\section{The globally superstrong case}

Suppose \(\kappa\) is \(\Cclass{n}\)-globally superstrong. Given
\(\lambda\geq\kappa\), take \(j\) witnessing this with \(t=j(\kappa)>\lambda\).
The measurable cardinal \(\kappa\) has unboundedly many inaccessibles
below it. The restriction \(V_\kappa\to V_t\) is elementary because
\(V_t\subseteq M\). Thus \(V_t\) sees unboundedly many inaccessibles.
They are genuine since \(t\in\Cclass{n}\). The arbitrarily high choices
of \(t\) give the proper class required by Theorem~\ref{th:rank}.

Use the superstrong lifting argument of [2, proof of Theorem 2 and
Lemma 3], as in the discussion preceding [1, Proposition 3.15]. It gives
a witness in the extension with the same target \(t\) and containing
\((V[G])_t\). Passing to the usual extender hull retains the target
because the hull contains all of \(V_t\) and the image of \(\kappa\).
The singular case of the lifting result matters here. If \(V\) takes
an inverse limit at \(t\) while the target takes a direct limit, the
generic is restricted as in [2]. The reflection argument above did
not identify these two forcing orders. By Theorem~\ref{th:rank},
\(t\) remains in \(\Cclass{n}\) in the actual extension. This proves
the first assertion for every \(\lambda\).

\section{Finite lifting at an arbitrary inaccessible cutoff}

\begin{lemma}\label{lem:finite}
Suppose \(\mu>\kappa\) is inaccessible, \(j:V\to M\) has critical point
\(\kappa\), and \(V_{j(\mu^{++})}\subseteq M\). Put
\(\rho=j(\mu)\) and \(t=j(\kappa)\). Then \(\Forc_\rho\) forces the
existence of an elementary embedding
\[
 e:H_{\mu^+}\longrightarrow H_{\rho^+},\qquad
 \operatorname{crit}(e)=\kappa,\quad e(\kappa)=t,\quad e(\mu)=\rho .
\]
The same set map works in the full class extension.
\end{lemma}
\begin{proof}
The rank inclusion makes \(\rho\) inaccessible in \(V\) and gives
agreement on its successors and the hereditary-size structure. Hence
the ground restriction
\(i=j\restriction H_{\mu^+}:H_{\mu^+}\longrightarrow H_{\rho^+}\)
is elementary. The size argument of Section 2 puts the initial
iterations and their factor maps up to the respective cutoffs in these
structures. At an inaccessible \(\xi\leq\mu\) whose image is inaccessible
in \(V\), \(j(\Forc_\xi)=\Forc_{j(\xi)}^M=\Forc_{j(\xi)}^V\).
Thus the target posets used below are the actual ambient posets.

For ground inaccessibles \(\sigma<\gamma\), the canonical tail
iteration from \(\sigma\) to \(\gamma\) in \(V[G_\sigma]\) is
\(\leq\sigma\)-directed closed. At coordinate \(\alpha\geq\sigma\)
the current \(\aleph_\alpha\) is at least \(\sigma\). A directed
family of at most \(\sigma\) collapse conditions has its union as a
lower bound. Recursively, a common strengthening of the restrictions
forces directedness of the coordinate family, so one may take a name
for such a bound. At each later regular direct limit the union of
the supports stays bounded there, and inverse limits add no further
restriction. Here we use the canonical tail iteration in the initial
extension. Closure of an arbitrary forcing-equivalent presentation
would require separate justification.

There is a least \(r\geq1\) with \(\mu\leq j^r(\kappa)\). Otherwise
the supremum of the critical sequence would be a fixed point
\(\zeta<\mu\) by regularity and \(j(\omega)=\omega\). The full-rank
inclusion would give a nontrivial elementary self-embedding of
\(V_{\zeta+2}\), contrary to Kunen's theorem. Compare [3, Lemma 2.8].
Set \(\sigma_a=j^a(\kappa)\) for \(0\leq a\leq r\). Then
\[
 \sigma_0=\kappa,\qquad \sigma_{r-1}<\mu\leq\sigma_r<\rho.
\]
The last inequality follows by applying \(j\) to the first strict
inequality. Each \(\sigma_a\) is inaccessible by induction, using
elementarity and the full ranks available in \(M\).

We first construct one suitable \(\Forc_\rho\)-generic extension.
Take \(G_{\sigma_1}\) generic. Since every condition of \(\Forc_\kappa\)
has rank \(<\kappa\), \(j\,''G_\kappa\subseteq G_{\sigma_1}\). The
ordinary lifting lemma gives \(i_0\) in the following sequence of lifts
for \(0\leq a<r\):
\begin{equation}\label{eq:lift}
 i_a:H_{\mu^+}^V[G_{\sigma_a}]
        \longrightarrow H_{\rho^+}^V[G_{\sigma_{a+1}}].
\end{equation}
Indeed the generics meet all dense sets in the respective structures,
which contain the posets and have the set-forcing theorem. The map is
obtained by interpreting images of names.

Given \eqref{eq:lift} with \(a<r-1\), the current target generic has
already supplied the source quotient generic \(K\) from \(\sigma_a\)
to \(\sigma_{a+1}\). The set \(i_a\,''K\), computed in
\(V[G_{\sigma_{a+1}}]\), is directed in the target tail from
\(\sigma_{a+1}\) to \(\sigma_{a+2}\). Its size is at most
\(\sigma_{a+1}\) by the direct-limit size bound at that inaccessible.
Directedness follows by mapping common extensions in \(K\). The tail
closure gives a master condition. Choose the next quotient generic
through it and apply the lifting lemma to obtain \(i_{a+1}\).
All these operations take place in the ambient extensions, since the
orders in the target structures are correct.

At the final step \(G_\mu\) has already been determined by \(G_{\sigma_r}\).
The source quotient from \(\sigma_{r-1}\) to \(\mu\) has size at most
\(\mu\leq\sigma_r\). The same argument in the tail from \(\sigma_r\)
to \(\rho\) gives a master for its image under \(i_{r-1}\), hence a lift
\[
 i_*:H_{\mu^+}^V[G_\mu]\longrightarrow H_{\rho^+}^V[G_\rho].
\]
This includes \(r=1\), when the intermediate sequence requires no
further steps after \(i_0\).

At \(\nu=\mu,\rho\) the initial forcing has size at most \(\nu\)
and preserves \(\nu\) and \(\nu^+\). The small-forcing name lemma,
using the \(\nu^+\)-chain condition, gives
\(H_{\nu^+}^V[G_\nu]=H_{\nu^+}^{V[G_\nu]}\). No later tail adds
hereditary-size \(\leq\nu\) objects, by coding them with relations on
\(\nu\) and using the closure just proved. Every set in the class
extension has a name from a bounded stage. Thus the two structures
in the display are the full structures in both the set and class
extensions.

The existence assertion of the lemma has only ordinal parameters
\(\kappa,\mu,t,\rho\). Some condition of \(\Forc_\rho\) forces it by
the truth lemma in the constructed extension. Weak homogeneity now
shows that the top condition forces it. This last step transfers
existence to every generic, without prescribing which ground map
must lift there.
\end{proof}

\section{Recovering a full embedding}

\begin{lemma}\label{lem:ext}
Suppose \(\mu,\rho\) are inaccessible and \(e\) is as in
Lemma~\ref{lem:finite}. There is a set-extender ultrapower
\(J:V\to N\) with critical point \(\kappa\),
\(J(\kappa)=t,\ J(\mu)=\rho\) and \(V_\rho\subseteq N\).
\end{lemma}
\begin{proof}
Put \(A=V_\mu\). For every \(a\in(V_\rho)^k\), \(k<\omega\), use
\[
 E_a=\{X\subseteq A^k:a\in e(X)\}.
\]
Every such \(X\) is in \(H_{\mu^+}\). Elementarity gives the ultrafilter
and projection laws, since the finite index maps are fixed. A bijection
\(b:\mu\to A\) lies in \(H_{\mu^+}\), and its image enumerates \(V_\rho\),
so one can equivalently use ordinal supports. Form the direct-limit
ultrapower with representatives \([f,a]\) for arbitrary \(f:A^k\to V\).
Use a common finite support for comparisons and ordinary choice of
witnesses for Łoś's theorem. Compare [3, Lemma 2.5].

To verify well-foundedness, suppose \([f_{i+1},a_{i+1}]\in[f_i,a_i]\)
for \(i<\omega\). Enumerate all entries of all supports in a countable
tuple, padding it if necessary. For each \(i\) use one finite subtuple
covering \(a_i,a_{i+1}\) with the corresponding two coordinate maps
\(\pi_i,\pi'_i\). Form
\[
 X_i=\{u\in A^{k_i}: f_{i+1}(\pi'_i u)\in f_i(\pi_i u)\}.
\]
The chosen target subtuple belongs to \(e(X_i)\). The sequence of the
\(X_i\), with its finite index data, belongs to \(H_{\mu^+}\), even
though the functions \(f_i\) may be arbitrarily large. Its image has
the same natural-number indices. The target tuple in \(H_{\rho^+}\)
witnesses simultaneous satisfaction of all the image tests. By
elementarity one tuple in \(A^\omega\) satisfies the source tests.
Evaluating the original functions on its indicated finite pieces
contradicts Foundation. Setlikeness of the set-extender ultrapower
now gives the transitive collapse \(N\) and embedding \(J\).

The subultrapower \(N'\) obtained from \(H_{\mu^+}\) is transitive
inside \(N\). For a member below an element represented by a function
valued in \(H_{\mu^+}\), pass to common support and replace offending
values on a null set by \(\varnothing\). The new function itself is in
\(H_{\mu^+}\), since a union of at most \(\mu\) hereditary closures of
size at most \(\mu\) has size at most \(\mu\). Hence the smaller collapse
is the restriction of the larger one. The elementary factor is
\[
 k:N'\longrightarrow H_{\rho^+},\qquad
 k([f,a])=e(f)(a),\qquad k(J(x))=e(x)\quad(x\in H_{\mu^+}).
\]
Every \(y\in V_\rho\) is in its range by the one-coordinate identity
function with seed \(y\). Induction on membership shows that its
preimage is \(y\) itself. Indeed all members of \(y\) have fixed
preimages, and membership is preserved and reflected on the range.
Thus \(V_\rho\subseteq N'\) and \(k\) fixes that rank pointwise.
Also \(k(J(\mu))=\rho\), whose preimage must be \(\rho\) since every
smaller ordinal is fixed. It follows that \(J(\alpha)=e(\alpha)\)
for \(\alpha\leq\mu\), proving all the assertions.
\end{proof}

\section{The ultrastrong case}

Suppose now that \(\kappa\) is \(\Cclass{n}\)-ultrastrong. Ordinary
ultrastrongness implies extendibility by [1, Proposition 2.2]. In
particular there are arbitrarily high inaccessibles, as is seen by
taking extendibility embeddings with the image of \(\kappa\) above
any prescribed bound and with enough rank above the image.

Given \(\lambda\geq\kappa\) choose a ground inaccessible \(\mu>\lambda\).
Use the hypothesis at \(\mu^{++}\) to obtain \(j\) as in
Lemma~\ref{lem:finite} with \(t=j(\kappa)\in\Cclass{n}\). The full
ranks in \(M\) show that \(t\) and \(\rho=j(\mu)\) are inaccessible in
\(V\). Moreover \(M\) sees \(t\) as measurable, so \(t\in L\) by the
same rank agreement. By Theorem~\ref{th:rank}, \(t\) is still
\(\Sigma_n\)-correct in the extension.

By Lemma~\ref{lem:finite} there is a set embedding \(e\) in that very
extension. Apply Lemma~\ref{lem:ext} there. It gives
\[
 J(\kappa)=t\in(\Cclass{n})^{V[G]},\qquad
 (V[G])_{J(\lambda)}\subseteq(V[G])_{J(\mu)}=(V[G])_\rho\subseteq N.
\]
This is the required witness for \(\lambda\). The argument used no
comparison of \(t\) with \(\lambda\), which completes the proof.

\section*{References}
\reference{[1] J. Cai and K. Tsaprounis.
\href{https://nyjm.albany.edu/j/2019/25-9p.pdf\#page=20}{On strengthenings of superstrong cardinals}.
\emph{New York Journal of Mathematics} 25 (2019), 174--194.}
\reference{[2] S.-D. Friedman.
\href{https://www.logic.univie.ac.at/~dsyfriedman/papers/lcs.and.l-like.univs.pdf\#page=4}{Large cardinals and L-like universes}.
\emph{Set Theory: Recent Trends and Applications}, Quaderni di Matematica 17 (2007), 93--110.}
\reference{[3] P. Holy, P. Lücke and S. Müller.
\href{https://arxiv.org/abs/2402.15788}{Outward compactness}. See Lemmas 2.5 and 2.8.}
\reference{[4] J. Bagaria and A. Poveda.
\href{https://arxiv.org/abs/1810.09195}{More on the preservation of large cardinals under class forcing}.
\emph{Journal of Symbolic Logic} 88 (2023), Section 8.}

\section*{Verification and scope}
\texttt{Correct.global} and \texttt{FiniteLift.ultrastrong} verify the reflection induction and the respective applications for a specified level and target. Both proofs use the rank lemma of Section 2. Its hypotheses include the complexity of the ground test, bounded names, homogeneity, the background lift, quotient closure and set-extender data. No derivation of the class forcing theorem is included.

\smallskip
\noindent The \href{https://github.com/Infinilux/xiaoti-kuangzuo/tree/a5af990433909a298d9e17c79a1f07a3e8bef6e7/research-audits/lean-preprint-cores}{Lean 4.36 proof companion} includes the statements of the checked results and the assumptions used. OpenAI Codex assisted with mathematical reasoning, formalization and manuscript preparation. This draft has not been externally refereed.
\end{document}